\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,booktabs,url}
\usepackage[margin=1.12in]{geometry}
\title[Graph layers for signed difference sets]{Graph layers for signed difference sets\\ of orders 384 and 448}
\author{A. J. Johnson}
\date{Version 1.2, 19 December 2026. Version 1.0: 13 December 2026,
doi:10.5281/zenodo.25145298. Preprint, not peer reviewed.}
\begin{document}
\begin{abstract}
We assemble signed difference sets from transversals of a subgroup
of order four and ternary functions on the quotient. The transversals
and quotient functions account for different characters. We determine
the range of two such constructions between orders 200 and 499.
They give eleven group and parameter rows at order 384 and eight at
order 448. An exponent bound for the transversal system and two finite
enumerations explain the missing groups within these constructions.
\end{abstract}
\maketitle
\raggedbottom

\noindent\textit{Status.} Machine-written preprint. Human understanding:
none. No person has read or checked the proofs, the programs or the
literature comparisons. The programs in \texttt{anc/} reproduce the
finite computations (Appendix A). Proposition 4 rests on one
enumeration program. Licence: CC BY 4.0.

\section*{Introduction}
Can one prescribe signs and holes on a finite group so that every
nonzero translation gives the same inner product? Gordon's signed
difference sets and the La Jolla table \cite{G,LJ} organize this question
by order, weight, correlation and group. For example, keeping the
parameters $(384,368,112)$ fixed while changing a cyclic factor
can change the feasibility of a construction. We describe the precise
role of the group in two layer constructions, and give pointwise
formulas for two examples with these parameters.

The census counts group and parameter pairs attained by the two
rules of Theorem 1 for $200\le v\le499$. Of 52 pairs at the four
possible parameter triples, the rules attain 19. The other 33 fail
at least one ingredient test. This leaves the unrestricted existence
problem and equivalence of individual words outside the census.

With no negative signs one recovers ordinary difference sets, including
the Menon family \cite{M1,M2,ADJS,Menon}. Its orders $4u^2$ are
squares, whereas 384 and 448 are not. For $k>0$ and zero correlation one obtains
group-developed weighing matrices \cite{AH,LS}. Other constructions for
signed difference sets use partial difference sets, products,
cyclotomic classes and spreads \cite{HCG,HW}. Our starting point is
the building set of Davis and Jedwab \cite{DJ}. The unsigned transversals
form a $(q,\sqrt{rq},r)$ building set relative to $A$. In Wong's
notation \cite[Definition 1.01, Theorem 3.03]{Wong}, take
$(\alpha,n,u,t,w)=(1,q,4,r,rq)$. This gives the two graph identities
in Section 1 and $4\mid q$. Corollary 3.09 treats transversals
and reduction by subgroups of $A$. Placing the
$r$ unsigned graphs of Section 1 in separate layers of an auxiliary
$C_r$ gives a relative difference set. At layer shift zero the graph
autocorrelations sum to $rq[0]+(rq/4)(J_H-J_A)$. At any other
layer shift the $r$ cross terms sum to $(rq/4)J_H$. Thus every
difference outside $A\times\{0\}$ occurs $rq/4$ times and no nonzero
difference inside occurs. The parameters are $(rq,4,rq,rq/4)$, here
$(64,4,64,16)$. This is the direct product case of Wong's
Proposition 3.07(b), which allows a central extension. See also
Wong and Ang \cite{WA} on the link with relative difference sets.

The weak exponent inequality also specializes Wong's work. Section 3
derives it directly and treats equality separately. The signed step
uses a different layer group $K$. Signed graphs supply the characters
nontrivial on $A$, quotient seeds supply the remaining nonprincipal
characters of $H$, and the layer sums govern the characters of $K$
alone. A single graph can have zeros among the first characters.
The relative difference set belongs to the unsigned union. Compare
the abelian Fourier setting of \cite{Pott}, disjoint Walsh supports
in \cite{Zhang,Bent} and ordinary difference sets on 2-groups
in \cite{Applebaum}.

The order-32 parameter results of Ar\'evalo and Masselot
\cite{Arevalo,Masselot} concern the quotient ingredients.
Section 4 rederives the needed seed obstruction.

This paper develops the MathMine B1, G1 and G2 records \cite{MM}.
The group table compares the construction with version 1.11 of that
project's classification of open rows of Gordon's table. The table
does not assert priority. Section 3 gives a direct bound in the
tradition of character methods for difference sets \cite{Turyn,Davis}.
Section 4 specifies the two finite parts of the obstruction proof.
The survey \cite{Survey}, deposited the same day as version 1.0 of
this paper, also gives the two recipes and their range.

\section{Two ways to fill the remaining layers}

All groups are finite abelian and written additively. Write $[x]$ for
a point mass, $J_U$ for the indicator of a subgroup, $X^*(x)=X(-x)$
and products for convolution. All words here are real. Set
$\widehat X(\chi)=\sum_x X(x)\chi(x)$ and call $\sum_x X(x)$ its sum.
A signed difference set on $G$ of order $v$ is a word $D$ with values
in $\{0,1,-1\}$ and $k$ nonzero entries satisfying
\[
 DD^*=(k-\lambda)[0]+\lambda J_G.
\]
For a ternary word of weight $k$ this is equivalent to constant
nonprincipal squared character magnitude $n=k-\lambda$, called its norm. Indeed inversion then gives
$\lambda=((\sum D)^2-n)/v$ and the coefficient at zero gives $k=n+\lambda$.

Let $H$ be a 2-group with a subgroup $A$ of order four. Write
$\pi:H\to Q=H/A$, $q=|Q|$, and let $K$ have order $m$.
A graph is a transversal of $A$, identified with its indicator $R$.
It need only be a section of sets. Choose $r=2$ or $4$ graphs $R_j$
and distinct positions $p_j\in K$. Require that for each $\chi$ nontrivial
on $A$ exactly one graph sum be nonzero, of squared magnitude $rq$.
This is the building set condition relative to $A$ in the terminology
of Davis and Jedwab. On $H\times K$ put $J_H-2R_j$ at $p_j$.
Write $B(t)=\sum_{x\in H}D(x,t)$ for the layer sums.

\noindent\textbf{Theorem 1.} Complete the word by either of the following rules.

\noindent\textbf{Pair.} For $r=2$ take a ternary word $E$ on $K$, zero at the graph
positions, with $EE^*=w[0]$, $w>0$. Take a ternary seed $f$ on $Q$
with $|\widehat f(\eta)|^2=q/(2w)$ for all $\eta\ne1$.
At every remaining position $t$ use $E(t)f\circ\pi$.
Then $B=2q\sum_j[p_j]+4uE$ where $u=\sum f$ is the
quotient sum. The lifted seed has layer sum $4u$ before signing.

\noindent\textbf{Quartet.} For $r=4$ require $m$ odd (the proof below
does not use this, and the census of Section 2 is the same without it). Take ternary seeds
$f_0,f_1,f_2$ on $Q$. For each $\eta\ne1$ exactly one seed sum must
be nonzero, of squared magnitude $q$. Use $f_i\circ\pi$ at three
distinct unused positions $t_i$, and zero elsewhere. Then
$B=2q\sum_j[p_j]+4\sum_i u_i[t_i]$ where $u_i=\sum f_i$
are quotient sums. Each lifted seed has layer sum $4u_i$.

In either case require $|\widehat B(\psi)|^2=4rq$ for $\psi\ne1$.
Then $D$ is a signed difference set with
\[
 v=4qm,\qquad n=4rq,\qquad s=\sum B,\qquad
 \lambda=(s^2-n)/v,\qquad k=n+\lambda .
\]

\noindent\textbf{Proof.} Evaluate at $(\chi,\psi)$. If $\chi|_A\ne1$, summing over
$A$ kills every pullback. The constants vanish and only one term
$-2\psi(p_j)\widehat R_j(\chi)$ remains, of squared magnitude $4rq$.
If $\chi\ne1$ factors through $\eta$ on $Q$, each graph sums
$\eta$ over $Q$ once, giving zero. Each pullback contributes four
times its quotient character value times its layer phase. In the pair case this
gives $16|\widehat f(\eta)|^2|\widehat E(\psi)|^2=8q$, even at
$\psi=1$. In the quartet case one term survives and gives $16q$.
For $\chi=1$ the transform is $\widehat B(\psi)$. Inversion now
proves the formula. All layers are ternary by construction.

\noindent\textbf{Integer tests.} For transversals the graph hypothesis is equivalent to
\[
 R_i R_j^*=(q/4)J_H\quad(i\ne j),\qquad
 \sum_j R_jR_j^*=rq[0]+(rq/4)(J_H-J_A).
\]
Indeed off the annihilator the cross products enforce at most one
nonzero sum and the second identity enforces exactly one of the
specified size. On the annihilator the sums are zero except at the
principal character, where they equal $q$. This proves both implications
by inversion. Specialize now to $(r,q,w)=(2,32,1)$ or
$(r,q)=(4,16)$. In the pair the perfect word is a signed point mass.
For either list of lifted seeds $F_i$
write $a_i=\sum F_i$, $N=4q$. Their tests are
\[
 N F_iF_j^*=a_i a_j J_H\ (i\ne j),\qquad
 N\sum_i F_iF_i^*=64N J_A+(\sum_i a_i^2-256)J_H .
\]
In fact $J_A$ evaluates to four on the annihilator and zero elsewhere.
Thus these tests require squared magnitude 256 from just one lifted
seed at every nonprincipal character trivial on $A$. The principal
terms follow by summation. No rounding of character sums is needed.

\noindent\textbf{Transfer.} In the displayed recipes distinct signed layers
$D_j,D_l$ have disjoint nonprincipal supports on $H$. This includes
the pair because its perfect word occupies just one site. Inversion
gives $D_jD_l^*=B(j)B(l)J_H/N$. For $t\ne0$ in $K$, every shift
$(h,t)$ therefore has correlation
$\sum_j B(j)B(j+t)/N=\lambda$ by the layer condition. This is
the cross-constant hypothesis and outer correlation calculation in
D. R. Schneider's transfer theorem, parts (a) and (b), in the
solverz P2 record \cite{P2} available by 4 December 2026.
The within-layer sum at $(h,0)$ still requires the graph and seed
identities. Compare the signed building sets in MathMine's
23 November account and the disjoint spectra and perfect words
in B1 (9 December 2026).

\section{Restriction on orders}

If a word $X$ has constant nonprincipal squared magnitude $c>0$,
its squared distance from any nonidentity translate is $2c$ by
subtracting the two correlation coefficients. Any two entries
therefore differ by strictly less than $\sqrt{2c}$, since the
differences sum to zero. The graph cross product also forces $4\mid q$.

\noindent\textbf{Pairs.} For $q\ge8$, every entry of $B$ is positive since
$2q>4\sqrt q$. Thus $E$ fills all remaining positions with one sign.
Its weight is $w$ and $(\sum E)^2=w$, forcing $w=1$, $m=3$.
Absorb the sign in $f$. The two nonprincipal characters now give
\[
 (4u-2q)^2=8q,\qquad q=2t^2,\qquad u=q/2\pm t,\qquad v=24t^2
\]
for a power of two $t$ (take $t=|u-q/2|$).
For $q=4$ a nonprincipal real quotient character exists since $Q$
has a cyclic factor of even order. Its squared seed sum $2/w$
is an integer square, impossible since $w$ is a positive square.
Thus $200\le v\le499$ forces $q=32$, $u=12,20$, $s=176,208$.

\noindent\textbf{Quartets.} A nonprincipal real quotient character forces $q$ square
by the sole surviving seed. Since $m\ge7$, only $q=4,16$ occur in
the interval. Write $b=B/4$ and $S=\sum_t b(t)=2q+\sum u_i$. Its principal moment is
\[
 m(q^2+\sum u_i^2)-S^2=(m-1)q.
\]
This is Parseval, with the principal term separated. For $q=4$,
$m\ge13$. Put $T=\sum b_i^2\ge16$. At most seven entries are
nonzero, so Cauchy's inequality gives
$4(m-1)=mT-S^2\ge(m-7)T\ge16(m-7)$, forcing $m\le9$.

For $q=16$ we have $m=7$. Subtract eight from every entry of $b$.
The four graph entries vanish and the variance is unchanged. Write
$a,h$ for the sum and sum of squares of the remaining three entries.
Then $7h-a^2=96$ and $a^2\le3h$, so $h\le24$, $|a|\le8$ and
$a^2\equiv2\pmod7$. Thus $|a|=3$ or $4$. The former gives $h=15$,
impossible for three squares modulo eight. For $h=16$ the squares
are $16,0,0$ in some order, since seven is no sum of two squares
and $3\cdot4<16$.

The survivors are $(q,m)=(16,7)$ with $(4,8,8)$ or $(8,8,12)$.
In both cases $B$ is constant 32 with a single change of $\pm16$,
so the full layer condition holds. The sums are 208 and 240.
In particular neither rule reaches layer order five or nine in this
interval. Both rules give $n=256$.

\section{A strict exponent bound for graph partitions}

\noindent\textbf{Theorem 2.} Suppose the graph condition of Section 1 holds
and $M=\sqrt{rq}$ is a power of two. By that condition every nonprincipal
character sum on a graph has magnitude zero or $M$. Write $N=|H|$, $d=\exp H$.
Then $d\le N/M$. Equality is impossible if $H$ has at least two cyclic
factors. This argument closes the high-exponent cases without using
dataset exclusions as hypotheses.

\noindent\textbf{Dyadic calculation.} For a character of order $d$, a nonzero
graph value $\alpha$ satisfies $\alpha\bar\alpha=M^2$. In
$\mathbb Z[\zeta_d]$, $1-\zeta_d$ is prime (the quotient has order
two), and 2 is a unit times its $d/2$-th power. Indeed the product
of $1-\zeta_d^j$ over odd residues $j$ is 2, and each factor is an
associate of $1-\zeta_d$ by the geometric sum in both directions.
Conjugation preserves this prime up to a unit, so comparing its powers
in the norm identity gives $\alpha/M\in\mathbb Z[\zeta_d]$.
Write this quotient in the integral power basis of length $d/2$.
The average squared modulus over odd conjugates is one, and by
orthogonality equals the sum of squares of the integer coefficients
(the average of $\zeta_d^{jt}$ over odd $j$ vanishes for $0<|t|<d/2$).
Thus $\alpha=M\zeta_d^b$ for some $b$. The same argument works at
each smaller even character order.

\noindent\textbf{Capacity.} Write $H=T\times C_d$ and $z=(0,d/2)$. Characters
with $\chi(z)=-1$ have order $d$. Choose one whose restriction to
$A$ is nontrivial. This is possible by first prescribing a character negative on $z$
inside $A$ if $z\in A$, or choosing any nontrivial character of $A$
and prescribing the sign independently otherwise. Use extension from
$A+\langle z\rangle$ (to adjoin a generator of relative order $l$,
choose an $l$-th root of its prescribed $l$-multiple).
Some transversal $R$ then has sum $M\zeta_d^b$. Bin its points by
the exponent of $\chi$. Subtracting opposite bins gives the power
basis coefficients, one of which has absolute value $M$. Each bin
has capacity $N/d$, so $M\le N/d$. This is also Wong's Theorem 4.03 (2024).
In that theorem use $n_0=d$, $m=M$, $w=M^2=rq$ and subgroup
$\ker\chi$. The quotient is cyclic of order $d$ and $A$ is not
contained in the kernel. Self-conjugacy holds since the odd part
of $d$ is one. The sole common prime is two, so the factor on
$|\ker\chi|$ is one.

\noindent\textbf{Equality.} Suppose $Md=N$ and $T\ne0$. For every
$\chi$ negative at $z$ and nontrivial on $A$, one bin is full and
the opposite bin empty in the contributing graph. A nonzero element
of $A\cap\ker\chi$ would pair two points of the full bin in a
single fibre. Hence each such restriction is faithful. This rules
out a plane. If $A$ is cyclic and $z\notin A$, extend the order-two
character of $A$ with value $-1$ on $z$. Its restriction is not
faithful, whatever the order of the extension. Thus $A$ is cyclic
with unique involution $z$.

Now choose an involution $\iota$ of $T$.
For any graph indicator $R$, Fourier inversion gives
\[
 R(x)-R(x+z)=\frac2N\sum_{\chi(z)=-1}\widehat R(\chi)\overline{\chi(x)}.
\]
Group the terms by orbits of odd powers. Each orbit has $d/2$
characters. Since $R$ is integral, taking the $j$th power of a
character for odd $j$ applies the corresponding Galois automorphism
to the sum. Orbits on which $\widehat R$ vanishes contribute zero. For an orbit with
$\widehat R(\chi)=M\zeta_d^b$ and $\chi(x)=\zeta_d^a$, the contribution
is $+1$ for $a=b$, $-1$ for $a=b+d/2$ and zero otherwise, since
$Md=N$. Translation by $\iota$ can only interchange the two signs.
Thus the left side modulo two is invariant under $\iota$. As $z\in A$,
$R(x)+R(x+z)$ is binary, so it too is invariant over the integers.
Extend the order-two character of $A$ and prescribe $-1$ on $\iota$,
possible since the sole involution of $A$ is $z$. This character
is trivial at $z$, so invariance gives $2\widehat R(\chi)=0$ for
every graph, contradicting the partition. This proves the bound.

Here $M=8$. A cyclic group violates even the weak bound.
For $N=128,64$ the weak thresholds are 16 and 8 respectively.
Strictness and the dyadic exponent reduce them to 8 and 4. In
particular all five primary types tested unsuccessfully at order
448 in G2 are eliminated at once. For comparison, the relative
difference set bound in \cite[Theorem 3.17(a)]{Schmidt}, credited
there to Ma, Pott and Schmidt (see also \cite{MS}), gives
$\exp(H\times C_r)\le8\exp A$ at $(64,4,64,16)$, namely 16
for a plane or 32 for a cyclic fibre.

\section{The two residual obstructions}

Write $[d_1,\ldots,d_l]$ for a product of cyclic groups. By Section 3,
at order 448 the only possibilities for $H$ are $C_2^{6-2j}\times C_4^j$
for $0\le j\le3$. All four occur below. At order 384 the partitions of
seven with parts at most three give eight types. Seven appear at
weight 336. We explain the missing type and the three further losses
at weight 368. These are obstructions to Theorem 1 only.

\noindent\textbf{Proposition 3 (seed).} No seed of sum 20 and norm 16
exists on $[2,2,8]$ or on a quotient with $|2Q|<4$.
On groups of order 32 this agrees with Ar\'evalo's census \cite{Arevalo}
(August 2026), which reports weight 28 only on $[2,4,4]$ and $[4,8]$.
The proof below does not use that census.

\noindent\textbf{Proof.} At sum 20 the seed has norm 16, hence weight
$16+(20^2-16)/32=28$. Thus $T=J_Q-f$ has four twos, four ones,
and $TT^*=16[0]+4J_Q$ by inversion. Two twos with equal doubles
would contribute eight at their involution difference. Hence
$|2Q|\ge4$. This removes $C_2^7$ and $C_2^5\times C_4$ since
$|2Q|\le|2H|$. For $H=C_2^4\times C_8$ the image $2Q$ is cyclic of
order at most four. The only possibility is $Q=[2,2,8]$.

For $[2,2,8]$ the anchored completion test in Appendix A gives
$192,680,652,0,0$ admissible prefixes at depths zero through four.
No placement of the four ones survives. This proves the claim.

\noindent\textbf{Proposition 4 (graphs).} On $[2,8,8]$ no subgroup of
order four admits the graph pair of Theorem 1.

\noindent\textbf{Proof.} A graph pair would give two support tuples,
one per graph, that are complements of each other, since every
character nontrivial on $A$ has exactly one nonzero graph sum.
The shear orbits in Appendix A cover all 19 subgroups.
For generator $002$ the admissible graphs yield 64 distinct support
tuples and none has its complement. The other three representatives
give no tuples. Thus the graph condition fails for both weights,
independently of the choice of seed.

\section{Two signed words of weight 368}

Here is a pointwise specification in the original coordinates of R2a
and D2G. A final coordinate $z\in C_{12}$ means $c=z\bmod4$ and
$t=z\bmod3$, or inversely $z=c+4((t-c)\bmod3)$. Both words at
$t=2$ use the same seed on $[2,4,4]$. Its value at $(x,b,c)$ is zero
if $x=0$ and $b,c$ are even, negative at
$(1,0,0),(0,1,0),(0,0,1),(1,3,3)$, and positive elsewhere.
For $t=0,1$ put $-1$ exactly at $a=L_t(y)$, and $+1$ elsewhere.
Read two-bit integers low bit first. Write $\oplus$ for bitwise
addition modulo two and $\langle g,y\rangle$ for binary dot product.
Use row $j=4x+2(b\bmod2)+(c\bmod2)$.

\noindent\textbf{R2a.} On $[2,2,2,4,12]$ use coordinates $(u,v,x,b,z)$.
Set $a=u+2v$, $y=2\lfloor b/2\rfloor+\lfloor c/2\rfloor$ and
\[
 L_t(y)=(\langle g,y\rangle+2\langle h,y\rangle)\oplus(t\,o),
\]
where $t\,o$ is the ordinary product of the layer index $t\in\{0,1\}$ and the
chart entry $o$, read as a two-bit integer.

\noindent\textbf{D2G.} On $[2,4,4,12]$ use coordinates $(u,d,b,z)$.
Set $x=d\bmod2$, $a=u+2\lfloor d/2\rfloor$ and
$y=\lfloor b/2\rfloor+2\lfloor c/2\rfloor$. For the two tags
$(l,h')$ in column $t$, put
\[
 e_l(y)=\langle\lfloor l/2\rfloor,y\rangle\oplus(l\bmod2),\qquad
 L_t(y)=e_l(y)+2e_{h'}(y).
\]
Here the high bit of $d$ belongs to the fibre. Addition of two low
bits can carry into it, so a direct product section is unnecessary.

\begin{center}
\small\begin{tabular}{lccc}\toprule
j & R2a $(g,h,o)$ & D2G 0 & D2G 1 \\\midrule
0 & 0,0,0 & 6,6 & 3,2 \\
1 & 0,1,1 & 0,4 & 3,0 \\
2 & 1,2,0 & 0,2 & 5,1 \\
3 & 2,2,2 & 7,6 & 5,4 \\
4 & 1,3,1 & 6,0 & 3,5 \\
5 & 3,1,3 & 1,2 & 2,6 \\
6 & 3,0,2 & 0,4 & 4,6 \\
7 & 2,3,3 & 6,0 & 5,2 \\
\bottomrule\end{tabular}
\end{center}

Each word has layer sums $(64,64,80)$, with 288 positive entries,
80 negatives and 16 zeros. Section 6 gives the same two graphs per
word in packed form. The affine test evaluates all 384 positions in
each case against the packed form. The latter is compared to both
signed lists in dataset 1.11, without allowing translation or sign change.

\section{Complete construction table}

\noindent\textbf{Corollary.} The following are exactly the group and parameter
rows reached by Theorem 1 in $200\le v\le499$. Each verdict is from
the MathMine 1.11 classification of rows of the La Jolla table.
The proof of completeness uses Sections 2 to 4, independently of those
verdicts. The table counts rows, without classifying equivalent words.

\begin{center}
\small\begin{tabular}{rrrlc}\toprule
v & k & $\lambda$ & invariant factors & 1.11 \\\midrule
384 & 336 & 80 & [2,2,2,2,2,12] & set \\
384 & 336 & 80 & [2,2,2,2,2,2,6] & set \\
384 & 336 & 80 & [2,2,2,2,24] & set \\
384 & 336 & 80 & [2,2,2,4,12] & set \\
384 & 336 & 80 & [2,2,4,24] & set \\
384 & 336 & 80 & [2,4,4,12] & set \\
384 & 336 & 80 & [4,4,24] & set \\
384 & 368 & 112 & [2,2,2,4,12] & set \\
384 & 368 & 112 & [2,2,4,24] & set \\
384 & 368 & 112 & [2,4,4,12] & set \\
384 & 368 & 112 & [4,4,24] & set \\
448 & 352 & 96 & [2,2,2,2,2,14] & set \\
448 & 352 & 96 & [2,2,2,2,28] & set \\
448 & 352 & 96 & [2,2,4,28] & set \\
448 & 352 & 96 & [4,4,28] & set \\
448 & 384 & 128 & [2,2,2,2,2,14] & set \\
448 & 384 & 128 & [2,2,2,2,28] & set \\
448 & 384 & 128 & [2,2,4,28] & set \\
448 & 384 & 128 & [4,4,28] & set \\
\bottomrule\end{tabular}
\end{center}

\noindent\textbf{Proof of attainment.} These data recode the G1 and G2 recipes.
The first three fields give the digits of the primary type $H$ and
two generators $a,b$ of $A$. Take the lexicographically least member
of each coset, sort these representatives and number them from zero.
Split each hexadecimal graph string into two equal halves $U,V$.
At representative $x_i$ use
$x_i+\operatorname{bit}_i(U)a+\operatorname{bit}_i(V)b$
where bit zero is least significant. Seed letters give signed strings
in the same representative order, pulled back to whole cosets.

For the first seven lines use graphs at $0,1$ in $C_3$ and the first
seed at 2 for weight 336. When present, the second seed at 2 gives
weight 368 instead. For the last four lines use graphs at $1,2,4,5$
in $C_7$ and the three seeds at $0,3,6$ for weight 384. To obtain
weight 352 replace the first seed by its binary complement. This
negates its nonprincipal sums and changes its sum from 12 to 4.
Combine the last primary axis and the layer by the Chinese remainder
theorem, taking residues in both coordinates.

{\small
\begin{verbatim}
2222222 1000000 0100000 c66aca0060a6cca0 3695caf09f563ca0   A
222224  100000  000002  1e2d330055782d00 66554b784b66331e   A
22228   10000   00004   1c7ad0b60ab17dc6 08c46ea20a4e286c   B
22244   10000   01000   b64ce040298cf808 19e3ea4ad37658a8   CD
2444    1000    0200    2b8e81244a40798c 6a65303fb349d5d0   CD
2248    1000    0004    78878877973dfb51 ededb8b83b6e0d58   CD
448     200     004     a05fc33c70251346 9090a6a680d5e3b6   CD
2244    0020    0102    ff0f0505 9336cc99 63c650af 55a569c3 EFG
222222  000001  000010  003c005a 0faa333c 335a69f0 66965566 EHI
22224   00002   00010   00aa05fa 2772369c 1b4e6336 3c965050 EHI
444     002     020     0a0a0c0c 36361be4 1de28d72 8b746a6a JKL

A ++++-++++0+0-0+0++00-+00-00++00+
B ++++-+++++00-+00+0+0-0+0-00++00+
C +-++-0+0+++++0+0-0+00+0++0+00+0-
D 0-0+-+++0+0+++++-++++++++++++++-
E ++++++++++++0000
F 0+0++0+0+-+++-++
G 0++0+00+00++++00
H 00++++00++-+++-+
I 0++0+00+0+0++0+0
J +++0+++0+++0+++0
K 0++++0--0++++0++
L 0+0++00++0+00++0
\end{verbatim}
}

Here are precise finite checks on the displayed data. For every
line and choice of seeds, for every $h\in H$, compute
$C(X,Y;h)=\sum_{x\in H} X(x+h)Y(x)$. For distinct graphs this is
$q/4$ and the sum of graph self-correlations takes values $64,0,16$
on $0,A\setminus\{0\},H\setminus A$ respectively. For distinct
lifted seeds the value times $N$ is $a_i a_j$, and the sum of their
self-correlations minus $64J_A$ is constant
$(\sum a_i^2-256)/N$. These checks involve at most 128 terms per
entry and are implemented in the accompanying program. The layer sums
are $(64,64,48)$ or $(64,64,80)$ for pairs and $32J_K\pm16[0]$
for quartets. Thus all the hypotheses of Section 1 hold, proving
attainment. For each weight at order 384 there are 15 primary types.
The exponent bound removes seven and Proposition 4 removes one.
Proposition 3 removes three more for weight 368 alone. At order 448
the bound removes seven of eleven types for each weight. The surviving
layer orders 3 and 7 are prime, so there is only one layer group
for each order.

\section*{Provenance}

\noindent\textbf{Parameter records.} Dates in this section are in 2026.
At order 32, Ar\'evalo \cite{Arevalo} (9 and 12 August) reports weight 28 on
$[2,4,4]$ and $[4,8]$ alone. Masselot \cite{Masselot} (12 August, revised
21 September) gives weight 20 on the six noncyclic groups.
The 18 November project fixture contains the exact seed of Section 5.
First attribution of those coordinates is unresolved.
The 1.12 credit register traces the cyclic weight-20 exclusion to
B. Schmidt's 1999 field-descent bound \cite{Schmidt1999}, as applied by
the credit audit.
For this exclusion see also the subsequent records of Schmidt (2001)
\cite{SchmidtRyser}, Leung and Schmidt (2005) \cite{FieldDescent},
Ar\'evalo \cite{Arevalo}, Masselot \cite{Masselot}, Schneider
(solverz, 7 November) \cite{SolverzRepo} and Stapleton (8 December)
\cite{Stapleton}, listed with their register dates in
\texttt{anc/data/credit-comparison.csv}.

\noindent\textbf{Historical comparison.} Version 1.11 records 19 set,
19 no set and 14 open among these 52 keys. The 19 set keys are
exactly the rows of Section 6. Its register gives MathMine first
public credit on 25 November for the eight order-448 rows and the
first four weight-336 rows printed above, and on 9 December for
the remaining three weight-336 rows. The four weight-368 rows
entered in 1.10. Their first public dates are blank in 1.11.
Priority remains undetermined. The solverz snapshot cited in
Section 1 lists all 19 keys as open.

\noindent\textbf{Comparison with 1.12.} On the same keys, the later
register has 20 set, 19 no set and 13 open. The single change is a set
for $(384,336,80)$ on $[2,8,24]$, recorded by V384-2 on
12 December. Its primary group $[2,8,8]$ fails the graph-pair test
of Proposition 4. The set shows that this failure is specific to
the construction. The 1.12 register leaves the first-public date
blank for this row and for the four weight-368 examples.
Version 3.0 of Gordon's table \cite{LJthree} (15 December) gives
no status opposite to 1.12 on these 52 keys. It lists 13 of the
20 set keys as Yes, with A.~J. Johnson as source, and the other
seven as Open: weight 336 on $[2,2,4,24]$, $[2,4,4,12]$ and
$[4,4,24]$, and the four weight-368 keys. Version 1.1 of
\cite{SchneiderData} (15 December) changes none of these keys.

For both order-384 triples the register assigns first credit to
D.~R. Schneider (solverz) for exclusions on
$[2,2,96]$, $[2,192]$, $[4,96]$ and $[384]$.
At order 448 it assigns him first credit for the cyclic exclusion
at each weight. The record dates these decisions between
22 October and 19 November 2026 and names the later deposit
\cite{SchneiderData}. It credits him also for both order-384
exclusions on $[2,2,2,48]$, after the project's 25 November record.
M.~D. Stapleton's deposit of 8 December \cite{Stapleton}
records the same exclusions on $[2,192]$ and $[384]$ at both
order-384 weights and on $[448]$ at both order-448 weights.
For $[2,224]$ at both order-448 weights the register credits
Leung and Schmidt's 2005 theorem \cite{FieldDescent}, with the
row applications by MathMine. These credits concern unrestricted
decisions. The comparisons by key and their source dates are in
\texttt{anc/data/credit-comparison.csv}. The two dataset records are cited in \cite{MM,MM12}.

\noindent\textbf{Coordinates and project dates.} At weight 368 the project
records are R2a on $[2,2,2,4,12]$ (10 December), D2G on $[2,4,4,12]$
and $[2,2,4,24]$, and S384 on $[4,4,24]$ (11 December).
G1 and G2 (11 December) give the graph recipes and obstruction
calculations. The four weight-368 words and the weight-384 control
on $[2,2,4,28]$ agree with both signed lists in 1.11. The other
14 words have different lists. Equality here allows reordering of
each list only. Equivalence under group operations remains untested.

\section*{Questions}

Can one rule out the graph pair on $[2,8,8]$ without sign lists?
The weight-368 row on $[2,2,2,2,24]$ is open in the 1.11 snapshot.
A separate MathMine argument (V384, 12 December 2026), using N384X
(11 December), proposes an exclusion by binary relabeling without
any graph or layer restriction. If sound, it also covers overlapping
spectra on that group. The census uses no part of that argument.
What structural conditions obstruct overlapping quotient spectra,
and how do their hypotheses compare with those of binary relabeling?

\section*{AI use}

Human understanding: none. The project owner, A. J. Johnson, directed
the work and chose this result for write-up. AI systems produced the
mathematics, the programs and the text: Codex sessions (OpenAI, GPT
models) and Claude Code sessions (Anthropic, Claude models).
They developed the constructions and proofs, searched the literature,
wrote the manuscript and replay code, and produced an internal referee
report and revision. Each project lane named below was a Codex
session, and none recorded the model version actually used. B1 (9 December) and R2a (10 December): no model named.
D2G (11 December): requested label Sol 6.2. S384, G1 and G2
(11 December): requested label Astra. THM384 and REF384 (12 December,
exposition and referee report): requested label Astra 6.3. L384
(13 December, manuscript of version 1.0): the prompt requested Sol 6.2;
the lane recorded the model as unknown.
Version 1.1 (14 December: citations, notation, replay layout) and
version 1.2 (19 December: AI systems, bibliographic details, later
public records) were made by Claude Code sessions with Claude Opus 5.5.
No person has reviewed the
mathematics, the programs or the literature comparisons. The finite
computations are reproduced by the programs in \texttt{anc/}. The
Zenodo record of version 1.0 contains \texttt{AI-USE.md}, which
describes the roles and the scope of the checks.

\appendix
\section{Reproducing the two finite obstructions}

The programs are in \texttt{anc/} and need Python 3.10 or later
with NumPy (pytest for the tests). From \texttt{anc/}, run
\texttt{python obstructions.py --check} for the two obstructions
alone. The command \texttt{python rebuild.py --paper} also rebuilds
the 19 words from \texttt{data/data.json}, checks all 7,808 shifts,
evaluates both charts of Section 5 pointwise and compares the printed
recipes, charts, tables and counts in \texttt{../main.tex} with the
data. With \texttt{--check} in place of \texttt{--paper} it also
compares the verdicts, signed lists and credit fields of datasets
1.11 and 1.12, read from the extract \texttt{data/release-extract.json}.
The tests run with \texttt{python -m pytest -q test\_rebuild.py}.

\noindent\textbf{Seed prefixes.}
Use lexicographic order on $[2,2,8]$, last coordinate fastest.
Translate one of the four twos to zero. Choose the other three as
an unordered subset of the 31 nonzero sites. Append ones in increasing
order among the remaining 28 sites. At depth $j$ count only prefixes
leaving at least $4-j$ unused sites above the last one. For $j=0$
all 28 are available. Do not divide the counts by four.

At each node form the full ordered histogram of the occupied sites,
adding $T(x)T(y)$ at $x-y$ for every pair. Reject a prefix if any
nonzero bin exceeds four. Both directions count even at involutions.
All contributions are nonnegative, so rejection is permanent. A leaf
has off-origin mass $12^2-20=124=31\cdot4$, so the cap also suffices.
Every completion has an anchored translate and an increasing chain.
The surviving prefix counts for $j=0,1,2,3,4$ are $192,680,652,0,0$.

\noindent\textbf{Subgroups and sections.}
On $H=[2,8,8]$ list the cyclic subgroups of order four and the
planes generated by two distinct involutions. There are $(32-8)/2=12$
cyclic subgroups and $7\cdot6/6=7$ planes. From each generator list
in the table below, close the subgroup under all shears adding
$\max(1,d_j/d_i)$ times coordinate $i$ to coordinate $j$ for $i\ne j$.
Subtraction inverts each shear. Compare the resulting sets of subgroups
with the full list, checking disjointness and union. These maps permute
characters by pullback, so one representative per orbit suffices.

Take the least member $x$ of each fibre. Write a transversal as
$x+a_x$, $a_x\in A$. Translate each graph separately by $-a_0$.
This preserves each support and gives $a_0=0$. For a fixed nontrivial
character $\beta$ of $A$, a channel consists of its 32 extensions
$\chi_c$ to $H$. Enumerate frequencies $c\in H$ using
$\chi_c(x)=\zeta_8^{\sum_i(8/d_i)c_ix_i}$ and test the restriction on
the generators. A column is $\sum_x\chi_c(x)\beta(a_x)$.
In the basis $1,\zeta_8,\zeta_8^2,\zeta_8^3$ reduce exponents by
$\zeta_8^4=-1$. By Theorem 2's dyadic calculation the allowed columns
are zero and $\pm8e_i$ for $0\le i<4$. Each accepted word has
16 nonzero columns, since orthogonality on $H/A$ gives total energy
$32^2$ and each such column contributes 64.

\noindent\textbf{Fibre equations and signs.}
For a plane use the channels taking generator exponents
$(0,4),(4,0),(4,4)$ modulo eight. Normalize both independent signs
to $+1$ at the identity coset only. Any two distinct channels determine
the point in each fibre. Their sign words must multiply pointwise to
a word in the third list. For a cyclic generator $g$ write
$a_x=(b_x+2c_x)g$ with binary digits. First enumerate the parity
signs $(-1)^{b_x}$ with $b_0=0$ (generator exponent four). For each
such word hold every $b_x$ fixed and enumerate the signs $(-1)^{c_x}$
with $c_0=0$, multiplying by $i^{b_x}$ (generator exponent two).
The exponent-six channel is the conjugate under frequency negation,
which commutes with complementation.

\noindent\textbf{Half sums.}
Split the section by middle-coordinate parity, constant on fibres
since $4A=0$. Order the 16 even representatives first, then the 16
odd ones, lexicographically within each half. Only the even half
contains zero. Use $2^{15}$ and $2^{16}$ choices respectively,
with no sign fixed in the odd half. Pair frequencies with middle
coordinate below four, in lexicographic order, with their translates
by $(0,4,0)$. With partial columns $L,R$ the full columns are
$U=L+R$ and $V=L-R$. Since $2L=U+V$ and $2R=U-V$, each partial
column must be in $4\mathbb Z^4$ with coefficient $\ell^1$ norm
at most eight. The program forms each half from two octets, joining
all opposite residues modulo four and testing this norm. It joins
halves of opposite residues modulo eight and tests both $U$ and $V$
against the full allowed list at every frequency. These residue tests
discard no allowed pair.

\noindent\textbf{Complement test.}
Encode nonzero columns as a 32-bit mask (first $U$, then $V$,
least significant bit first). After enforcing the fibre equations,
keep distinct tuples of masks, one component per retained channel in
a fixed order. Count ordered hits by looking up the simultaneous
32-bit complement of each tuple in that same collection. Such a hit
is equivalent to a graph pair, since each extension must occur exactly
once. Channel sizes below count normalized words before the plane
join (sorted) or before the cyclic lift (parity only). The 64 tuples
in the first row count supports, irrespective of multiplicity.

\begin{center}
\small\begin{tabular}{lrlrr}\toprule
generators & subgroups & channel sizes & tuples & hits \\\midrule
002 & 6 & 2944 & 64 & 0 \\
004,040 & 1 & 2688, 2688, 2688 & 0 & 0 \\
004,100 & 6 & 128, 128, 3840 & 0 & 0 \\
102 & 6 & 3840 & 0 & 0 \\
\bottomrule\end{tabular}
\end{center}

The enumeration follows S384 and G2 (11 December 2026) with the
middle-coordinate split of REF384 (12 December 2026). The companion
program uses integer sums of at most 32 signed units per coefficient.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}